\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\IfFileExists{tikz.sty}{\usepackage{tikz}}{}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\ifdefined\tikzpicture
  \newcommand{\mapgrid}[1]{%
    \begin{tikzpicture}[x=10pt,y=10pt,line width=.9pt]
      \draw[step=2,black!45,line width=.3pt] (0,0) grid (20,4);
      #1
    \end{tikzpicture}}
  \newcommand{\horpair}[1]{%
    \draw (#1,0) rectangle ++(4,2);
    \draw (#1,2) rectangle ++(4,2);}
  \newcommand{\vertpair}[1]{\draw (#1,0) rectangle ++(2,4);}
  \newcommand{\votes}[2]{\node at (#1,1) {#2};\node at (#1,3) {#2};}
\else
  \newcommand{\mapgrid}[1]{%
    \begingroup\setlength{\unitlength}{10pt}%
    \begin{picture}(20,4)
      {\color{black!45}\linethickness{.3pt}%
       \multiput(2,0)(2,0){9}{\line(0,1){4}}\put(0,2){\line(1,0){20}}}%
      \linethickness{.9pt}#1
    \end{picture}\endgroup}
  \newcommand{\horpair}[1]{%
    \put(#1,0){\framebox(4,2){}}\put(#1,2){\framebox(4,2){}}}
  \newcommand{\vertpair}[1]{\put(#1,0){\framebox(2,4){}}}
  \newcommand{\votes}[2]{%
    \put(#1,1){\makebox(0,0){#2}}\put(#1,3){\makebox(0,0){#2}}}
\fi
\newcommand{\pairing}[1]{\mapgrid{%
  #1\vertpair{18}%
  \votes{1}{5}\votes{3}{55}\votes{5}{30}%
  \votes{7}{5}\votes{9}{55}\votes{11}{30}%
  \votes{13}{5}\votes{15}{55}\votes{17}{30}\votes{19}{30}}}

\title{Merging districts can cost a party all its seats}
\author{Chris Ozols}
\thanks{ORCID \href{https://orcid.org/0009-0006-8231-7061}{0009-0006-8231-7061}}
\date{December 27, 2026}
\subjclass[2020]{91B12 (primary), 91B14 (secondary)}
\keywords{redistricting, superdistricts, single transferable vote, proportional representation}

\hypersetup{pdftitle={Merging districts can cost a party all its seats},pdfauthor={Chris Ozols}}

\begin{document}

\begin{abstract}
D.~DeFord asked for examples of unfair superdistricts. Under single transferable vote with two parties and party-line ballots, a party with 30\% of the votes can go from 30\% of the seats to none. For groups of $k\ge2$ districts with equal turnout of at least $k+1$ each, the increase in absolute statewide seat--vote share error has supremum $1/(k+1)$. Lean~4 verifies this sharp bound. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle
\vspace{-1.1\baselineskip}

\section{Which districts go together?}\label{sec:example}

D.~DeFord asks the following in \emph{GerryProjects}~\cite[Section~2.3, p.~7, ``Vote distribution'']{D}.
\begin{quote}\small
Some people have proposed multi representative districts with some sort of transferable vote mechanism as a solution to gerrymandering. This is a little tough to analyze given the current voting data that exists, is there a way to formalize this given the current data? One model for this is to take a given districting plan ans form ``superdistricts'' by merging adjacent districts together (several states like Alaska and Iowa form their state senate districts from state house districts in this fashion) and then electing multiple representatives for the superdistricts equal to the number of districts that were merged together. Can you prove that this is always at least as far as voting in the original districts? Alternatively, can you find or characterize examples where this method is particularly unfair?
\end{quote}

We answer the request for examples in one voting model. We read ``far'' as ``fair'' and use statewide proportionality. A merger can turn exact proportionality into a shutout.

\smallskip
\noindent\textbf{Model.} Parties A and B each run one candidate per district. Each district elects one by plurality. Voters rank all candidates strictly, their own party ahead of the other. A superdistrict joins $k$ districts connected by shared edges and elects $k$ of their candidates by single transferable vote (STV). The integer Droop quota for $T$ ballots is $Q=\lfloor T/(k+1)\rfloor+1$. Our error is $|S-p|$ for A's statewide seat share $S$ and vote share $p$.

\smallskip
\noindent\textbf{Example.} Each square shows A's votes out of 100. Voters rank their local party candidate first. A wins the six squares marked 55. It has 600 of 2,000 votes and 6 of 20 seats, both 30\%. Both maps use six horizontal and four vertical dominoes.

\begin{center}
\begin{tabular}{@{}c@{\qquad}c@{}}
\pairing{\horpair{0}\vertpair{4}\horpair{6}\vertpair{10}\horpair{12}\vertpair{16}}&
\pairing{\vertpair{0}\horpair{2}\vertpair{6}\horpair{8}\vertpair{12}\horpair{14}}\\
\textbf{A wins no seats}&\textbf{A wins six seats}
\end{tabular}
\end{center}

The quota is 67. On the left, in each $(5,55)$ pair B's 95 transfers 28 to B's 45, giving 73. In vertical pairs B starts at $(70,70)$ or $(95,95)$ and wins the second seat with 73 or 123.

On the right, in each $(55,30)$ pair B's 70 transfers 3 to B's 45. Of the tallies $55,30,48$, A's 30 is lowest. Its elimination gives the other A candidate $55+30=85$ and the second seat.

Transfers stay within each pair, so the choice of neighbors matters. DeFord, Ratliff and Veomett~\cite[Sections~2.2 and~6.1]{DRV} found generally favorable results in simulations of such mergers. The seat distributions tended to center closer to proportionality. They name Louisiana and Nebraska as possible exceptions. In Nebraska's simulated mergers the Democrats won as few as 8 seats, with 15 under the enacted map and 19.71 as the proportional number~\cite[Section~5.1 and Table~3]{DRV}. Our constructed worst cases under strictly party-line voting rule out a guarantee in this model. They are not forecasts.

\section{How much can the error increase?}\label{sec:bound}

A merger partitions the districts into superdistricts. We keep voters, candidates and rankings fixed, restricting each ballot to the eligible names. A \emph{solid coalition} for a slate is a group of voters who rank every name on it above every outsider. Each party's voters form one. Within each party the order is arbitrary.

\subsection*{The count}
Each ballot starts at weight one. Credit it to its highest-ranked continuing candidate. If there are as many continuing candidates as vacancies, elect them all. Otherwise, if the highest tally $z$ satisfies $z\ge Q$, elect its holder and multiply each ballot weight in that pile by $(z-Q)/z$. If no one qualifies, eliminate a candidate with the lowest tally, keeping weights unchanged. Remove the elected or eliminated candidate and transfer the pile to the next continuing choices. Repeat until all seats are filled. Use exact fractions. In ties, give priority to earlier districts in reading order, then to A before B. Elect the first or eliminate the last. A wins a plurality tie.

The following guarantee is known. Benade, Buck, Duchin, Gold and Weighill~\cite[Theorem~1 and Corollary~1]{B} give it and a consequence for two coalitions. Their Appendix~A uses random transfers of whole ballots. We give the proof for our fractional rule.

\begin{lemma}[Quota certificate]\label{lem:quota}
Let $1\le t\le k$ be an integer. A slate of at least $t$ candidates backed by a solid coalition of at least $tQ$ voters wins at least $t$ seats, however others vote.
\end{lemma}

\begin{proof}
Let $s$ count slate candidates elected by quota and $c$ those still continuing. While $c>0$, the coalition's ballots have stayed on the slate. Each quota winner retains exactly $z-(z-Q)=Q$ in weight, so at least $(t-s)Q$ of the coalition's weight remains on the $c$ candidates.

Initially $s+c\ge t$. Only an elimination from the slate could first violate this inequality, and then $c=t-s>0$ just before elimination. Those $c$ candidates together have at least $cQ$, so someone reaches quota and no elimination is possible.

If the count ends by electing all remaining candidates, the slate wins $s+c\ge t$ seats. If $k$ candidates win by quota with $s<t$, then $c\ge t-s>0$. At least $Q$ of coalition weight remains, even after the last surplus transfer. Yet the total left is $T-kQ<Q$ by the definition of $Q$.
\end{proof}

The upper bound in the next theorem is close to known results. For $T\ge k(k+1)$, Garg, Gurnee, Rothschild and Shmoys~\cite[Proposition~1]{G} show that a party with vote share $q$ in a superdistrict wins $\lfloor qk\rfloor$ or $\lceil qk\rceil$ seats. Their formula~(2) for proportional approval voting, a closely related rule, gives the same bound $1/(k+1)$. They design maps for a whole state. We start from a given plan and compare its mergers.

\begin{theorem}\label{thm:sharp}
Fix $k\ge2$. Suppose turnout is $n\ge k+1$ in every district and each superdistrict joins $k$ districts. The error after merging is at most $1/(k+1)$. Over all such plans and turnouts, the supremum of the increase in error is $1/(k+1)$, hence one third for pairs.

There are grids with zero original error on which the increase approaches this bound. Two mergers into congruent $1\times k$ bars give different outcomes on each grid. For every party-line ranking, one shuts A out and the other preserves zero error.
\end{theorem}

\begin{proof}
Let A win $s$ seats with $a$ votes in a superdistrict of turnout $T=kn$. Then $a\le(s+1)Q-1$ by Lemma~\ref{lem:quota} if $s<k$, and by $T<(k+1)Q$ if $s=k$. Since $Q\le T/(k+1)+1$,
\[
 \frac aT-\frac sk
 \le \frac{1}{k+1}+s\left(\frac1T-\frac1{k(k+1)}\right)
 \le \frac{1}{k+1}.
\]
Here $T\ge k(k+1)$. Applying the argument to B bounds the opposite difference. Equal turnout and equal seat counts make $p-S$ the average of the signed differences. This bounds the merged error and its increase, since the original error is nonnegative.

\smallskip
\noindent\emph{Construction.}
For an integer $r\ge2$ set
\[
 w=r(k+1)+1,\qquad p=\frac rw,\qquad h=\frac{11}{20},\qquad
 \ell=\frac{kp-h}{k-1}.
\]
Since $k\ge2$ and $1+1/r\le3/2$, we have $kp=k/(k+1+1/r)\ge4/7>h$. Also $p<1/(k+1)<h$, so $0<\ell<p$. Take $n=20(k-1)(k+1)w$ to make $np,nh,n\ell$ integers.

In each row of a $k\times w$ grid repeat a block of $k+1$ squares $r$ times, then add one last square with A share $p$. Within a block A's share is $\ell$ in the first $k-1$ squares, $h$ in the next and $p$ in the last. The first $k$ shares sum to $kp$, so each block and the whole grid average $p$. Only the $h$ squares elect A. That gives A exactly $kr$ of $kw$ seats, again a share of $p$.

\smallskip
\noindent\emph{Shutout.}
In each block join the first $k$ squares of each row horizontally. Join the leftover column vertically. Also join the extra column vertically. Each bar has A share $p$. Since $n\ge(k+1)w$, B's vote count satisfies
\[
 T(1-p)=\frac{kT}{k+1}+\frac{T}{(k+1)w}
 \ge \frac{kT}{k+1}+k\ge kQ.
\]
Lemma~\ref{lem:quota} gives the shutout. The increase is $p=r/(r(k+1)+1)$, which tends to $1/(k+1)$.

\smallskip
\noindent\emph{Proportional merger.}
Shift each horizontal bar one square to the right and use the first column of each block vertically. Keep the extra column vertical. Each vertical bar has A share at most $p$, so B still takes all its seats. Each horizontal bar replaces one $\ell$ with $p$, giving A $nx$ votes where $x=kp+p-\ell$. We have $x=(k+1)p-\ell<1$. Also
\[
 p-\ell=\frac{h-p}{k-1}>\frac{1}{2(k+1)}
 >\frac{k}{(k+1)w}=\frac{k}{k+1}-kp,
\]
since $h>1/2$, $p<1/(k+1)$ and $w>2k$. Thus $nx>T/(k+1)$, so A has at least $Q$ votes. B has more than $(k-1)n$ votes and $Q\le n$ since $T/(k+1)<n$. The lemma gives A one seat and B the remaining $k-1$. The $kr$ horizontal bars restore all $kr$ seats for A.
\end{proof}

\section{A statewide tie}\label{sec:tie}

Take a $2\times3$ grid with 18 voters per square. A's counts are $4,6,8$ in the top row and $10,12,14$ in the bottom row. Each party has 54 votes and three seats. For pairs $Q=13$. Leave the right column vertical and pair the rest horizontally. The A totals are $10,22,22$. With 10 for A, B has $26=2Q$ and wins both seats. With 22 for A, both parties have a quota and split the seats. So A wins two of six. Leave the left column vertical instead. The totals are $14,14,26$. The first two pairs split and A sweeps the third, winning four of six.

On larger grids the same two choices can give A shares approaching one quarter and three quarters. For integers $t\ge1$ put $m=2t+1$ and take $6m$ voters per square on a $2\times m$ grid. In column $j=1,\ldots,m$ give A
\[
 a_j=2m+2(-1)^{j-1}(j-1-t)\quad\text{above},\qquad
 a_j+2m\quad\text{below}.
\]
Since $|j-1-t|\le t$, we have $m+1\le a_j\le3m-1$. A wins just the bottom row. Reflecting the columns preserves the sign and negates the factor $j-1-t$, so $a_j+a_{m+1-j}=4m$. The rows average $2m$ and $4m$, giving A half the votes.

Here $Q=4m+1$. Each vertical pair has between $4m+2$ and $8m-2$ votes for A out of $12m$, so it splits. In the top row $a_j+a_{j+1}=4m+2(-1)^j$. The pair directly below has $4m$ more A votes. For odd $j$, B therefore has $8m+2=2Q$ above and the bottom pair splits. For even $j$, the top pair splits and A has $2Q$ below. With only the right column vertical, horizontal pairs start in odd columns. A wins $t+1$ seats. With only the left column vertical, they start in even columns and A wins $3t+1$ seats. Dividing by $2m=4t+2$ gives the two limits.

\subsection*{Limits of the model}
In these examples party-line voting fixes the seat totals regardless of the order within each party. First choices alone do not. In the left pairing of Section~\ref{sec:example}, let the 95 B voters in each square marked 5 rank the A candidate in the neighboring 55 square second. Keep every first choice. Now B's surplus of 28 goes to A, who wins with 83. A gets six seats again. DeFord leaves the fairness measure open. Ours captures only statewide proportionality. The model omits candidate entry, changes in turnout, truncated ballots and crossover voting. The run's page has further examples.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The full check passed on December 26, 2026, with Lean~4.35.0 and Mathlib commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. There are no assumed theorems. The ColdHarvest client built the project and replayed the proof with Lean's kernel on the author's computer. An AI model judged the match between the statement and the question.

The declaration \texttt{Superdistricts.sharp\_superdistricts} proves Theorem~\ref{thm:sharp}. It allows arbitrary partitions for the upper bound and supremum. For each $k,r$ it gives two partitions into bars at the stated grid size and turnout. It also gives the two shares in Section~\ref{sec:tie} for each $t$, including two and four seats at $t=1$, and both limits. In each family every district has voters of both parties and no tie. The original result is proportional. Both mergers work for every solid profile, including one that ranks each voter's local party candidate first.

For $k=2$ and $p=1/2$ under the theorem's hypotheses it also gives $b\le S\le1-b$ with $b=(n-Q+1)/(2Q)\to1/4$ as $n\to\infty$. Indeed, averaging $a\le(s+1)Q-1$ gives $n\le(2S+1)Q-1$ for A and likewise for B, and $Q/n\to2/3$.

The Lean proof establishes the quota guarantee for party slates. The main declaration does not state Lemma~\ref{lem:quota} for general slates or specify grid entries, bar placements or individual transfers. It does not cover the example with 100 voters per square or the change of second choices.

The full Lean project is at \url{https://doi.org/10.5281/zenodo.25674924} and on the run's page at \url{https://coldharvest.io/run/302}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) wrote and criticized the proof in ColdHarvest run 302 on December 26, 2026 (problem \mbox{CH-221106}). ColdHarvest is a public record of AI attempts on open problems. No hint was given.
\item GPT-6.3 Astra wrote the Lean proof and compared its statement with the question.
\item GPT-6.3 Astra wrote this paper from the run's proof. Claude Opus 5.6 \mbox{(Anthropic)} directed the drafting and recounted the main example.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
DeFord, Ratliff and Veomett's simulations already include mergers that worsen proportionality, and the upper bound is close to known results, as described in Section~\ref{sec:bound}. We found no earlier construction that proves the sharp bound or a shutout for every party-line ranking. Our searches ran through December 26, 2026, and were not exhaustive.

\end{document}